\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,fancyhdr,microtype,tikz}
\definecolor{ink}{HTML}{142F47}\definecolor{sea}{HTML}{076A69}
\usepackage[colorlinks,urlcolor=sea,linkcolor=sea]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{corollary}{Corollary}
\newcommand{\head}[1]{\textbf{\color{sea}#1}}
\newcommand{\page}{\clearpage}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\hypersetup{pdftitle={The Limits of Scalar Accreditation in Joint Resource and Transmission Adequacy},pdfauthor={Justin Candler}}
\begin{document}
\thispagestyle{empty}
{\color{sea}\small NOUS ENTERPRISES LLC \hfill 16 DECEMBER 2026}\par
{\color{sea}\rule{\linewidth}{1pt}}\vspace{0.5in}

{\color{ink}\fontsize{26}{31}\selectfont\bfseries The Limits of Scalar Accreditation in Joint Resource and Transmission Adequacy\par}
\vspace{12pt}
{\Large Uniform error, shared rankings and the cost of deliverability}\par
\vspace{16pt}
Justin Candler \quad $\cdot$ \quad Version 0.5
\vspace{0.35in}

\head{Abstract}\par
How accurately can one set of resource credits summarize the shortage risk of competing portfolios as transmission conditions change? We consider a finite procurement menu, nonnegative additive credits and a separate nonincreasing risk curve for each operating regime. For every error tolerance we identify a finite system of linear inequalities whose feasibility is equivalent to the existence of a satisfactory score. Infeasibility yields a checkable collection of conflicting portfolio comparisons. For each score we measure its largest risk gap across reversed comparisons and ties. Half the smallest such gap is the minimum uniform error. The optimal conservative upper estimate has twice this worst-case error. The characterization also accommodates interval bounds on portfolio risk.

We study six awards on each of four modified IEEE networks. On the 14-bus system, both June rating regimes select the same best pair. Each permits an exact score on its own. Sharing credits forces at least 55.03 MWh of uniform error over 72 hours. For shortage budgets from 304.904337 MWh up to but excluding 414.966718 MWh, every common score also misclassifies an award. Lean proofs cover the general fitting argument and these boundaries on the rounded inputs. The observed demand shapes and constructed stress laws support a conditional planning comparison.
\vfill
{\small\head{Keywords}\quad resource adequacy, transmission planning, capacity accreditation, expected unserved energy, formal verification}
\page
\section{What does a capacity total preserve?}
Suppose a planner can procure two of four generators. There are two candidate generators at each of two sites, one site on either side of a transfer constraint. When the interface becomes constrained, the location of both awards matters. A planner might try to repair an inaccurate total by changing the credit assigned to each site or by fitting a better curve from credited megawatts to expected shortage. Can either remedy succeed?

There are three different decisions. A planner may want to rank one marginal addition at today's portfolio, decide whether a procurement clears one reliability requirement, or estimate risk across many portfolios and future conditions. Success on the first task does not imply success on the other two. A single binary decision can also survive an inaccurate numerical approximation if the errors fall far from its threshold.

\subsection{What the December reference already covers}
The North American Electric Reliability Corporation (NERC, 2026) treats accreditation as a planning instrument. Its discussion explicitly anticipates the interaction between the generation mix and the grid. Table~\ref{nerc} uses printed page numbers. The document is a technical reference. We infer no mandatory procurement rule from it.

\begin{table}[h]\small
\caption{Which questions remain after the NERC reference?}\label{nerc}
\begin{tabularx}{\linewidth}{@{}p{.14\linewidth}XX@{}}\toprule
Pages & Treatment in the reference & Question investigated here\\\midrule
2--6 & Static values, all hours, benchmarking, correlated weather and the computational burden of nodal detail. & Can a fixed ordering survive even if all input risk values are correct?\\
9--12, 22--23 & Portfolio interactions, saturation, incremental and average contributions. & Can changing all weights at once recover the ordering across a menu?\\
15, 18--21 & Neighboring systems, deliverability and transfer assumptions affect the assessment. & Can the same weights work after a directional limit changes?\\
24--25 & The choice of reliability metric affects the numerical credit. & How large an error is unavoidable within one metric?\\
26--28 & Planners may retest portfolios, include critical events in optimization or combine these procedures. & Can a finite certificate establish that further scalar calibration is futile?\\\bottomrule
\end{tabularx}
\end{table}

In Table 5.3 on p.~25, NERC reports at-criterion wind effective load carrying capability (ELCC) of 15\% using expected unserved energy (EUE) and 7\% using loss-of-load expectation (LOLE). These values concern a particular system and distinct objectives. Their eight-point spread does not prove an error in either estimate. Our test fixes the target before asking how well any score can represent it.
\page
\section{Decision model and intellectual lineage}
\head{The menu.} Let $X\subseteq\{0,1\}^n$ be a finite nonempty collection of admissible procurement choices. Membership encodes the procurement rules, including indivisibility, exclusions and quantity limits. Adequacy is assessed after choosing $x$. Let $j$ index a finite nonempty collection of planning regimes. A regime can specify a weather law, operating rights, topology, forecast information and network ratings. A regime is known when interpreting the score. Future outcomes within that regime need not be known to the operator.

For illustration, let $\omega$ denote a full year of joint conditions under law $P_j$. With load shedding $\ell_{bt}$ in MW and interval lengths $\Delta_t$ in hours, define
\[
 R_j(x)=\inf_{\pi\in\Pi_j(x)}\E_{P_j}
 \left[\sum_{t,b}\Delta_t\,\ell_{bt}(x,\omega,\pi)\right].
\]
The policy set enforces physical restrictions and agreement of decisions at indistinguishable histories. We assume nonempty policy sets and finite risk. The representation theorem takes the resulting numbers as inputs. A poorly specified dispatch or probability law remains a separate source of error.

\head{The restricted information.} A single vector $w\in\R^n_+$ gives $s(x)=w^\top x$. Each regime gets an arbitrary nonincreasing real function $f_j$ on the observed scores. The estimate is $f_j(s(x))$. Larger scores can never imply larger predicted shortage within a regime. An intercept is immaterial. We impose no smoothness, parameter count or linearity on $f_j$. Equal scores must give equal predictions. A nonmonotone lookup table with distinct codes could memorize any finite menu. The order restriction gives a capacity score its interpretation.

\head{Prior work.} Scott (1964) relates finite measurement problems to linear inequalities. Taylor and Zwicker (1992) characterize weighted voting using trading transforms. In electrical service allocation, Candler (2026a, sections 4--6) studies fixed packing rules for applicants consuming scarce network capacity and the welfare cost of a limited number of rows. Here resources provide service, portfolios may have fixed cardinality, and the loss is numerical risk error. Consider two admissible portfolios with risks $(0,10)$ in one regime and $(10,0)$ in another. A ceiling of 10 accepts both in both regimes. Every common ranking nonetheless incurs a conflict of 10. Predicting 5 everywhere attains the best symmetric error of 5. Thus even perfect classification at a specified threshold leaves the magnitude question open.

For a fixed score, the fitting problem is a special case of uniform isotonic regression after reversing the order (Stout, 2018). ESIG (2023, p.~62) already advocates testing the selected portfolio in a probabilistic model. We combine the order and fitting arguments to quantify the cost of a common resource score across network conditions. We make no priority claim for the underlying mathematical tools or for portfolio retesting.
\page
\section{A sharp test for any finite menu}
The planner may only have lower bounds $L_j(x)$ from scarcity cuts and upper bounds $U_j(x)$ from feasible schedules. Assume $L_j(x)\le U_j(x)$ are finite. We require a single prediction to cover every value in each interval. This is a robust specification. Wide intervals can reflect incomplete computation. Set $L=U=R$ for exact risks.

For fixed $w$ define the largest conflict, including ties, as
\begin{equation}
 D(w)=\max_{j,x,y:\,s(x)\le s(y)} \{U_j(y)-L_j(x)\},\qquad
 D_*=\min_{w\ge0}D(w). \label{gap}
\end{equation}
The diagonal $x=y$ includes interval width. The minimum exists since only finitely many weak orders occur. No compactness of the weight domain is needed.

\begin{theorem}[Uniform and conservative estimates]\label{fit}
The smallest worst absolute error over all weights, curves, regimes, portfolios and values in the stated intervals is $D_*/2$. If each prediction must bound the entire interval from above, the smallest worst overestimate is $D_*$. Both optima are attained.
\end{theorem}
\begin{proof}
Fix weights. At $s(x)\le s(y)$, a symmetric error at most $e$ requires
\[
 U_j(y)-e\le f_j(s(y))\le f_j(s(x))\le L_j(x)+e .
\]
For an upper estimate the left endpoint becomes $U_j(y)$. This yields both lower bounds. For attainment set
\[
 M_j(t)=\max_{y:\,s(y)\ge t}U_j(y)
\]
on the observed scores. As $t$ increases the candidate set shrinks. Moreover
$U_j(x)\le M_j(s(x))\le L_j(x)+D(w)$. Thus $M_j$ is a conservative fit, and $M_j-D(w)/2$ has symmetric error at most $D(w)/2$ throughout every interval. For nonnegative risks one may truncate a negative symmetric prediction at zero. Minimize over $w$.
\end{proof}

\head{Interpretation.} If all risk values are exact, a positive gap records a genuine ordering conflict or an incompatible tie. With intervals the same formula measures the guarantee possible from the supplied bounds. For example, a single portfolio with interval $[0,10]$ alone forces symmetric error 5 under this specification. No portfolio interaction is needed. Section~\ref{cert} separates uncertainty about the risks from evidence of unavoidable conflict.
\page
\section{Certificates of failure and success}\label{cert}
The unknown weights need not be searched on a grid. Fix $d\ge0$ and form one row $a=x-y$ for every comparison $(j,x,y)$ with $U_j(y)-L_j(x)>d$. Stack the rows in $A_d$. This includes $x=y$. If a single interval has width greater than $d$, its row is zero, and $0\ge1$ correctly declares infeasibility. Equality of width and tolerance adds no row. Equivalently one can check the widths first and then use distinct pairs only.

\begin{theorem}[Comparison certificate]\label{lp}
$D_*\le d$ holds exactly when $A_dw\ge\mathbf 1$ has a solution $w\ge0$. If infeasible, there is a nonzero vector $\lambda\ge0$ with $A_d^\top\lambda\le0$. The entries may be taken as integers.
\end{theorem}
\begin{proof}
Each selected comparison requires $s(x)>s(y)$ to avoid a conflict larger than $d$. For finitely many rows, rescale by the reciprocal of the smallest positive difference. With no rows the condition is vacuous. Conversely any solution enforces all required strict comparisons. For the alternative, write $A_dw-z=\mathbf1$ with $w,z\ge0$. Farkas' lemma gives a multiplier satisfying $\lambda^\top A_d\le0$, $-\lambda^\top\le0$ and $\lambda^\top\mathbf1>0$ in the infeasible case. Normalizing the sum to one gives a nonempty rational polytope with a rational vertex. Clear denominators. Conversely multiplying feasible inequalities by such a vector gives $0\ge\lambda^\top A_dw\ge\lambda^\top\mathbf1>0$.
\end{proof}

When all awards have equal size, each row sums to zero. A nonpositive weighted column sum must then vanish in every coordinate. Thus the certificate is a multiset of comparisons in which every generator appears equally often on both sides. Rows may come from different regimes. With variable sizes, coordinatewise dominance suffices. Restricting the test to balanced pairs can miss longer certificates.

\head{Computation.} Sort zero and the distinct nonnegative differences $U_j(y)-L_j(x)$. The first feasible value is $D_*$. Binary search needs at most $\lceil\log_2 m\rceil$ feasibility tests for $m$ candidate values, since the largest is feasible. Verify a feasible vector at the optimum and an infeasibility multiplier at its immediate predecessor for a positive optimum. This test has up to $|J||X|^2$ comparisons. Enumerating $X$ can itself be prohibitive.

\head{A lower bound that survives better dispatch.} Replace each difference by $L_j(y)-U_j(x)$. An infeasibility witness now forces error above $d/2$ for \emph{every} realization in the intervals. Conversely failure of this weaker test to find a witness leaves the question open. Section 8 treats the sensitivity of the optimal error to changes in the endpoints.
\page
\section{Two zones and a reversible bottleneck}
Each zone has 100 MW of residual demand during an event lasting $h$ hours. Choose exactly two of four fully available, freely curtailable 100 MW units, $A_1,A_2,B_1,B_2$. In a year there is one event with probability $p$ and none otherwise. All other hours are served. The lossless interface carries signed flow $F\in[-K_{BA},K_{AB}]$ in MW with nonnegative limits. No other resource, storage or external assistance is available.

\begin{center}
\begin{tikzpicture}[font=\small]
\node[draw=sea,fill=sea!5,rounded corners,align=center,minimum width=3.6cm,minimum height=1.45cm] (a) at (0,0) {\textbf{Zone A}\\100 MW load\\Candidates $A_1,A_2$};
\node[draw=sea,fill=sea!5,rounded corners,align=center,minimum width=3.6cm,minimum height=1.45cm] (b) at (9,0) {\textbf{Zone B}\\100 MW load\\Candidates $B_1,B_2$};
\draw[->,thick,ink] ([yshift=5pt]a.east)--node[above]{$K_{AB}$}([yshift=5pt]b.west);
\draw[<-,thick,ink] ([yshift=-5pt]a.east)--node[below]{$K_{BA}$}([yshift=-5pt]b.west);
\end{tikzpicture}

{\small Figure 1. Arrows denote alternative directions of one signed flow.}
\end{center}

One award in each zone serves both loads locally. With both units in A, imports to B cover at most $K_{AB}$. Dispatching 100 MW locally plus $\min(100,K_{AB})$ for export attains the cut bound. Reversing the roles gives the other case. Thus annual EUE in MWh is
\[
 R_j(AA)=p_jh_j(100-K_{AB,j})_+=a_j,\quad
 R_j(BB)=p_jh_j(100-K_{BA,j})_+=b_j,\quad R_j(AB)=0 .
\]
Here $AA$ and $BB$ denote the two same-zone awards and $AB$ any of the four split awards. The positive part is $(z)_+=\max(z,0)$.

\begin{corollary}[Directional regimes]
On this menu, $D_*=\min\{\max_j a_j,\max_j b_j\}$.
\end{corollary}
\begin{proof}
Write $a^*=\max_j a_j$, $b^*=\max_j b_j$. For $d<\min(a^*,b^*)$, the split pair $A_1B_1$ must outrank $AA$ and $A_2B_2$ must outrank $BB$, using regimes attaining the respective maxima. Adding the two inequalities contradicts equality of total scores. For $a^*\ge b^*$ assign weights zero in A and one in B. The order is $AA,AB,BB$ from low to high. Its largest conflict is $b^*$. Reverse the weights otherwise. Adding a common positive constant to all credits preserves this fixed-size ordering.
\end{proof}

For a symmetric constrained link and any EUE budget between zero inclusive and the same-zone loss exclusive, the same addition argument rules out exact acceptance by a single threshold. Two requirements, at least one award per zone, recover the decision exactly. A fully deliverable interface removes this obstruction.
\page
\section{How large is the loss?}
Set $p=0.05$ and $h=12$ hours. At 40 MW of transfer in either direction a same-zone award leaves 60 MW unserved for 12 hours when the event occurs. Its conditional loss is 720 MWh. Weighting by event probability gives 36 MWh per year. A split award has zero loss. No fitted scalar can uniformly separate these values to within less than 18 MWh per year.

\begin{table}[h]\small
\caption{Exact illustrative sensitivities. All risk and error columns are MWh/year. Limits are MW. Each row through West allows its own choice of weights.}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}\toprule
Case & $K_{AB}/K_{BA}$ & $h$ & $p$ & $AA$ & $BB$ & Symmetric & Upper\\\midrule
Base & 40/40&12&.05&36&36&18&36\\
Long event &40/40&48&.05&144&144&72&144\\
Upgrade &80/80&12&.05&12&12&6&12\\
Full transfer &100/100&12&.05&0&0&0&0\\
Rare event &40/40&12&.01&7.2&7.2&3.6&7.2\\
East &40/100&12&.05&36&0&0&0\\
West &100/40&12&.05&0&36&0&0\\\midrule
\multicolumn{6}{@{}l}{East and West, separate curves and common weights}&18&36\\
\multicolumn{6}{@{}l}{Equal mixture, one unconditional EUE target}&9&18\\\bottomrule
\end{tabular*}
\end{table}

\head{The distinction between conditioning and averaging.} The East regime rewards holding at least one B unit. The West regime rewards holding at least one A unit. Each alone has an exact score. Together they require contradictory orderings even if the risk curve can change. When instead averaging the two annual laws equally, both same-zone portfolios have EUE 18. The smaller approximation error for the mixture answers a less demanding question. A regulator concerned with each regime cannot substitute the mixture guarantee.

\head{Duration and cost.} The base and long events have identical occurrence probability. For a same-zone award both yield 0.05 expected shortage events per year, while expected shortage hours rise from 0.6 to 2.4. At a constant value of lost load $v$ dollars/MWh, increasing both limits from 40 to 80 MW avoids $24v$ dollars per year for that award and zero for a split award. This is a gross avoided-loss calculation. Project choice also requires cost, timing, alternatives and customer-specific damages. When harm varies with duration, a single multiplier on EUE loses information.

\head{Numerical control.} We solved all six dispatch problems in each of seven rows using a separate linear program and compared each to the cut formula. All 42 matched within $10^{-8}$ MW. A search over $3^4$ weight vectors attained the analytic lower bound in all nine tests. The proof covers arbitrary nonnegative real weights. The grid search alone would establish only upper bounds.
\page
\section{Storage changes the underlying risk}
A separate error can arise before accreditation begins. If storage must charge before an outage is known, event-specific preparation can understate physical risk even with a perfect portfolio representation. Let $q$ denote preparation, $i$ an outage, and $C_i(q)$ the minimum shortage with subsequent corrective action. For a common feasible preparation set $Q$,
\[
 \max_i\inf_{q\in Q}C_i(q)\ \le\ \inf_{q\in Q}\max_i C_i(q).
\]
For every common $q$ each individual infimum is at most $C_i(q)$. Taking the maximum and then the infimum proves the inequality. Both sides measure worst-event energy, distinct from annual EUE.

\subsection{A two-site lower bound}
A prior modified 118-bus experiment (\href{https://doi.org/10.5281/zenodo.25310769}{10.5281/zenodo.25310769}, sec.~8) used four-hour blocks, a shared 31.95 MW charging right and a 0.9 conversion factor. Two separate outages restrict imports at different sites. Using the experiment's supplied site inequalities, a common worst shortage $W$ in MWh must satisfy
\begin{align*}
 W&\ge4(78-59.8-0.9q_1),\\
 W&\ge4(71-40.825-0.9q_2),\qquad q_1+q_2\le31.95 .
\end{align*}
Averaging gives $W\ge2(48.375-0.9\cdot31.95)=39.24$ MWh. The allocation $q_1=839/90$, $q_2=4073/180$ MW exhausts the budget and equalizes the displayed expressions. That proves tightness for these rows. Feasibility of the full network additionally requires a dispatch witness.

The companion study (\href{https://doi.org/10.5281/zenodo.25310769}{10.5281/zenodo.25310769}) reproduced an exact common cost of 39.24 MWh and a separate cost of 5.68 MWh. Two of 27 comparisons have separated bounds. The remaining 25 leave equality unresolved. The 33.56 MWh difference here measures the effect of giving the operator advance information. Both calculations report MWh, but this worst-event difference and the error in expected loss over a 72-hour window measure different effects. Adding them has no justification.

\subsection{Using certificates without confusing their direction}
For a fixed portfolio and law, a necessary cut gives a lower bound on shortage. A feasible policy respecting the operator's information gives an upper bound. If the lower bound exceeds the risk budget, reject. If the upper bound meets the budget, accept within the stated model. Otherwise refine the dispatch. A feasible anticipative schedule cannot establish the required upper bound when common preparation is mandatory. Likewise a screen that detects no violation provides no assurance of feasibility.

When a line rating, charging restriction or network matrix changes, recompute the relevant bound or verify its transfer conditions. Holding on to the former numerical bound can invalidate exclusion. These precautions determine whether the intervals in Theorem~\ref{fit} are admissible.
\page
\section{From a comparison to an integer witness}
A system operator needs to know which comparisons made a proposed score impossible. Theorem~\ref{lp} supplies a separation argument. A second proof constructs the combination by eliminating one coordinate at a time. It avoids assuming a linear programming solver returns a correct infeasibility certificate.

\subsection{Elimination of strict inequalities}
Write each row as $t_i+c_i z>0$, where $z\ge0$ is the last weight, $c_i$ is an integer and $t_i$ is linear in the remaining weights. Keep $t_i>0$ for $c_i\le0$. For each $c_p>0$ and $c_q<0$ impose
\[
 (-c_q)t_p+c_pt_q>0 .
\]
These conditions are necessary by positive combination. To prove sufficiency, put zero and all $-t_p/c_p$ with $c_p>0$ in a lower list. Put $-t_q/c_q$ with $c_q<0$ in an upper list. Every lower entry lies strictly below every upper entry. Choose the midpoint of the maximum lower and minimum upper, or the maximum lower plus one if the upper list is empty. The zero-coefficient rows already hold.

In dimension zero, any remaining strict row asserts $0>0$. Trace one such row backwards. A retained row contributes a nonpositive coefficient in the removed coordinate. Each mixed row contributes zero there. Positive integer combinations preserve these signs. The resulting tree expands to a nonempty integer multiset of the original rows with nonpositive column totals. In reverse, a strictly feasible vector gives every such combination positive value, contradicting those totals. This proves the alternative constructively at the level of finite elimination, with classical choice allowed in the formalization.

\subsection{How risk uncertainty changes the bound}
Suppose every lower and upper endpoint moves by at most $\delta$. For any fixed weights each eligible difference moves by at most $2\delta$. Take the maximum over comparisons and the minimum over the same weight family. The change in the optimum is at most $2\delta$ for the conservative estimate and $\delta$ for symmetric error. A change in risk inputs may change the optimal weights without violating either bound.

There is an exact case. Replace every $[L,U]$ by $[L-\delta,U+\delta]$, with $\delta\ge0$ and no clipping. Each difference rises by exactly $2\delta$. All minimizing rankings remain optimal. Thus a common uncertainty radius adds directly to the symmetric error and twice to the conservative error. Clipping a lower endpoint at zero can break this equality. The perturbation bound still applies.
\page
\section{A controlled network experiment}
Does changing the network invalidate a fixed ordering even when a planner can recalibrate its conversion to risk? We hold the candidate menu fixed and vary two transmission rating patterns. Four meshed topologies provide different paths through which the same two injections can flow.

\subsection{Terminal selection and network equations}
We take active branches, series reactances and taps from MATPOWER's case14, case\_ieee30, case118 and case300 (Zimmerman et al., 2011). The reference bus supplies imports. The two largest non-reference active loads in the source file identify the candidate buses. Only their locations are retained. All other buses are transit nodes. Network size therefore measures the electrical detail of a three-terminal experiment. It is a poor proxy for portfolio complexity.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Case & Branches & Source & A & B & Independent hourly LPs\\\midrule
14 &20&1&3&4&15,552\\
30 &41&1&5&8&15,552\\
118 &186&69&59&116&15,552\\
300 &411&7049&138&192&15,552\\\bottomrule
\end{tabular}
\end{center}
With oriented incidence matrix $D$, series reactance $x_e$, tap $\tau_e$ and angle vector $\theta$, use
\[
 f=F\theta,\quad F=\operatorname{diag}(100/(x_e\tau_e))D,\qquad D^\top f=g+\ell-L.
\]
The reference angle is zero. A stored zero tap denotes unity. All phase shifts are zero. We neglect losses, shunts, voltage limits, reactive power and unit commitment. In each hour minimize $\ell_A+\ell_B$ subject to nodal balance, generation bounds, $0\le\ell_i\le L_i$ and $|f_e|\le k_e$. Imports are bounded by available supply. There is no storage, ramp limit or commitment state in this experiment. Hourly decisions require no future information. Section 7 treats a distinct model in which preparation is consequential.

Let $H_{ei}$ be the signed line response to 1 MW injected at the source and withdrawn at $i$. Define
\[
 k_e=\max\{0.1,\ \alpha |H_{eA}|+\beta |H_{eB}|\}\ {\rm MW}.
\]
Regimes 0 and 1 use $(\alpha,\beta)=(22,55)$ and $(55,22)$ MW respectively. An upgrade adds 20 MW to each coefficient before applying the floor. It leaves reactance unchanged. These constructed ratings deliberately favor different locations. All comparisons share the original topology. They are neither measured thermal limits nor contingency studies.
\page
\section{Chronology and compound stress}
\head{Observed input.} We use total PJM load as a common temporal shape. The supplied EIA extract contains 4,079 consecutive hourly UTC interval ends between January 1 at 06:00 and June 20 at 04:00, 2025. We split the first 4,032 observations into 56 disjoint 72-hour blocks. From each consecutive group of 28 blocks we select the block with highest mean load. The 47 trailing observations do not fill another block. Both shapes are divided by the first group's mean of 99,171.393 MW. This is deliberate selection of stressed windows. The second window tests transfer to another shape. It is not a random sample of future operating conditions.

\begin{center}\small
\begin{tabular}{@{}lllr@{}}\toprule
Role & First UTC end & Last UTC end & Source rows\\\midrule
Training & Jan 22, 06:00 & Jan 25, 05:00 & 509--580\\
Transfer & Jun 12, 06:00 & Jun 15, 05:00 & 3893--3964\\\bottomrule
\end{tabular}
\end{center}

\head{Constructed law.} For each window the three mutually exclusive paths place a centered 0-, 36- or 72-hour stress interval into the same load shape $s_t$ with probabilities 0.50, 0.30 and 0.20. For the middle path the affected hours are 19 through 54 inclusive. The same event indicator drives all five inputs. No independence assumption is made among them.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Quantity & Ordinary hour & Compound stress hour\\\midrule
Residual demand at each bus (MW)&$82s_t$&$90.2s_t$\\
Existing dispatchable supply per bus (MW)&52&36\\
Maximum source injection (MW)&105&60\\
Availability of each conventional candidate &95\%&65\%\\
Availability of each wind candidate &60\%&10\%\\\bottomrule
\end{tabular}
\end{center}
Each location offers one conventional unit (F) and one wind unit (W). Each has 60 MW nameplate. F denotes a dispatchable candidate subject to the displayed derating. All six pairs have 120 MW nameplate. Output is curtailable. The primary metric is probability-weighted unserved energy per 72-hour window. We also retain individual path losses, expected hours of shortage and energy shed beyond hour twelve of continuous interruption.

The demand series contains no measurements of the hypothetical generators, ratings, outage probabilities or customer damages. Three paths permit exact summation of this discrete law. No sampling standard error can measure the uncertainty in its specification. We therefore vary the stress design explicitly.
\page
\section{A test of the common score}
\subsection{A second route to the dispatch solution}
Let $z_i$ be the net import at candidate bus $i$. Eliminating the other bus angles gives $f=Hz$. Given local supply upper bounds $G_i$ and source cap $C$, minimize
\[
 \sum_{i=A,B}(L_i-G_i-z_i)_+
 \quad\text{over}\quad -G_i\le z_i\le L_i,\quad
 0\le z_A+z_B\le C,\quad |Hz|\le k .
\]
At fixed $z_i$, dispatch $\min(G_i,L_i-z_i)$ and shed the residual. This reconstructs feasible local balance and proves the reduction. Split the polygon at $z_i=L_i-G_i$. Each piece has an affine objective whose minimum is attained at a vertex. The implementation enumerates those vertices after retaining the extreme normalized line inequalities. A separate full-angle linear program uses all original branches and nodal balances. Both implementations share the parsed case data and rating construction.

\subsection{Results for the six awards}
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
June case & $F_AW_A$ & $F_AF_B$ & $F_AW_B$ & $W_AF_B$ & $W_AW_B$ & $F_BW_B$\\\midrule
14 / 0 &304.9&38.5&304.9&395.8&860.6&562.8\\
14 / 1 &415.0&37.8&362.1&304.9&859.8&304.9\\
30 / 0 &305.1&40.6&304.9&415.5&862.3&605.9\\
30 / 1 &1194.2&70.5&627.1&304.9&902.4&304.9\\
118 / 0 &305.2&66.4&304.9&602.0&897.7&1123.5\\
118 / 1 &1198.8&71.1&629.1&304.9&903.1&304.9\\
300 / 0 &305.2&71.1&304.9&629.1&903.1&1198.8\\
300 / 1 &1198.8&71.1&629.1&304.9&903.1&305.2\\\bottomrule
\end{tabular}\par
\smallskip Expected unserved energy in MWh per 72 hours. The suffix denotes rating regime.
\end{center}

The conventional pair minimizes shortage in all eight rows. Both conventional profiles dominate their local wind counterparts hour by hour. The two same-site pairs nevertheless reverse order on the 14-bus grid. The pair at A has 257.849841 MWh less risk in regime 0 and 110.062381 MWh more in regime 1. Any common ranking must tie or reverse at least one comparison. These differences and the computations below use risks rounded individually to one millionth of a MWh.
\page
\section{When a numerical error changes the decision}
A planner with a single shortage ceiling may care only which portfolios pass. For a budget $B$, declare a portfolio acceptable in regime $j$ when $R_j(x)\le B$. Can one nonnegative credit vector separate acceptable from unacceptable awards if the score threshold can change by regime?

\head{A sharp answer on the 14-bus menu.} In order $F_A,W_A,F_B,W_B$, the weights $(3,1,2,0)$ give scores $(4,5,3,3,1,2)$ in the table's column order. Substituting the six scores in the upper envelope of Theorem~\ref{fit} gives a largest excess of 90.895927 MWh in regime 0 and 110.062381 MWh in regime 1. The opposing same-site comparisons on the preceding page supply the matching lower bound. The best uniform error is therefore 55.0311905 MWh and the best conservative error is 110.062381 MWh. Both regimes still award the highest score to $F_AF_B$.

A classification error is unavoidable exactly when
\[
 304.904337\le B<414.966718\quad\text{MWh}.
\]
Throughout that interval only the A pair passes among the two same-site pairs in regime 0. In regime 1 only the B pair passes. Strictly ranking each passing pair above each failure would reverse the same comparison. At the upper endpoint the A pair also passes in regime 1. Below the lower endpoint neither same-site pair passes. To check sufficiency outside the interval, weights $(4,1,2,0)$ give scores $(5,6,4,3,1,2)$. Directly ordering the six risks shows every pass strictly outranks every failure in each regime there. A threshold between the classes implements the decision. An extreme threshold handles a constant decision.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
June network & First impossible budget & First feasible budget above it\\\midrule
14 & 304.904337 & 414.966718\\
30 & 304.904337 & 605.850903\\
118 & 304.904337 & 1,123.516750\\
300 & 304.904337 & 1,198.834136\\\bottomrule
\end{tabular}\par
\smallskip Common credits and separate score thresholds. Each row has one interval of impossible decisions. Budgets are MWh per 72 hours.
\end{center}

The table is a retrospective calculation. We sorted distinct risk values in the two June regimes. The set of passes stays fixed between successive values and changes at equality. In each resulting interval we tested all 48 strict score orders described in Section~\ref{verify}. This is a feasibility test at each budget. In general a different vector can be chosen for a different budget. The common lower endpoint reflects these particular inputs.
\page
\section{What fixed weights cost}
Separating the two rating regimes allows two different credit vectors. The common test allows just one, but still grants each regime its own best monotone risk curve. This isolates the loss attributable to ordering.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Case & June 0 & June 1 & June common & Jan common & All four\\\midrule
14 &0&0&55.03&55.03&55.03\\
30 &0.12&117.18&150.47&344.42&344.42\\
118 &112.93&116.88&409.31&721.11&721.11\\
300 &117.01&117.01&446.96&763.44&763.44\\\bottomrule
\end{tabular}\par
\smallskip Minimum attainable maximum absolute error, MWh per window. Each column refits weights.
\end{center}

\begin{center}
\begin{tikzpicture}[x=.019cm,y=.78cm,font=\small]
\foreach \n in {0,100,200,300,400,500}{
\draw[black!14] (\n,.5)--(\n,4.45);
\node[below] at (\n,.45){\n};}
\foreach \y/\k/\a/\b in {4/14/0/55.03,3/30/117.18/150.47,2/118/116.88/409.31,1/300/117.01/446.96}{
\node[left] at (0,\y){\k};
\draw[sea!45,line width=2pt] (\a,\y)--(\b,\y);
\fill[ink] (\a,\y) circle(2.6pt);
\fill[sea] (\b,\y) circle(2.8pt);}
\node[anchor=west,ink] at (0,5){\textbf{Separate weights} (worse regime)};
\node[anchor=west,sea] at (300,5){\textbf{Common weights}};
\end{tikzpicture}\par
{\small Figure 2. June error from restricting the same weights to both rating patterns.}
\end{center}

In case 14 the whole June loss arises from requiring the same weights. In the other cases a single regime already entails error. Even a planner who can update the weights whenever ratings change may need an additional locational constraint or a portfolio test.

\head{A location sensitivity.} After the main experiment we moved the terminals to every pair among the five highest-demand non-reference buses, preserving each network's original rating vectors. Of 40 site pairs including the four primary cases, 35 had positive common error above $10^{-6}$ MWh. In 20 the common error exceeded the worse separate optimum by more than that tolerance. Three pairs in case 14 and two in case 30 admitted exact common rankings to numerical precision. Network constraints alone are insufficient to infer a ranking failure. These counts describe the chosen design, with no interpretation as population frequencies.
\page
\section{What three accreditation methods select}
A score that accurately identifies a preferred award may still assign poor risk estimates elsewhere. We evaluate both errors. All methods use the same January regime 0 baseline without candidates. Let $E$ denote its expected loss, $E_i$ the loss with candidate $i$ and $E_i^P$ that with an always-available 60 MW replacement at the same bus.

\begin{itemize}
\item \textbf{ELCC.} Add candidate $i$ and find the largest constant total load increment preserving EUE at or below $E$, splitting the increment equally between A and B. Use 40 bisections on $[0,240]$ MW after checking the upper endpoint.
\item \textbf{Marginal reliability improvement (MRI).} Assign $60(E-E_i)/(E-E_i^P)$ MW. The perfect reference is local and denominators can differ. The 60 MW block is finite. A zero denominator makes the ratio undefined.
\item \textbf{Direct loss of load (DLOL).} Average the available MW of each candidate over all baseline shortage hours, weighting each hour by its path probability. This uses available production, since the candidate is absent from baseline dispatch.
\end{itemize}

These are operational definitions inspired by NERC (2026, pp.~11--14). They do not reproduce an operator's tariff, equilibrium, reserve requirement or proprietary implementation. In particular, MRI based on finite increments and local normalizers need not have the same substitution properties as the marginal market mechanism in Zhao et al. (2026).

\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}\toprule
Case & Method & $F_A$ & $W_A$ & $F_B$ & $W_B$ & Highest scoring pair\\\midrule
14 & ELCC &51.49&27.66&32.33&12.23&$F_AF_B$\\
30 & ELCC &50.35&27.77&31.18&11.39&$F_AF_B$\\
118 & ELCC &51.39&28.68&22.64&5.23&$F_AW_A$\\
300 & ELCC &51.52&28.79&21.47&4.41&$F_AW_A$\\\midrule
14 & MRI &48.69&29.40&51.30&20.23&$F_AF_B$\\
30 & MRI &48.62&30.01&51.65&19.47&$F_AF_B$\\
118 & MRI &48.86&30.64&55.10&13.69&$F_AF_B$\\
300 & MRI &48.88&30.71&55.75&12.35&$F_AF_B$\\\midrule
All & DLOL &50.70&25.50&50.70&25.50&$F_AF_B$\\\bottomrule
\end{tabular}\par
\smallskip January credits in MW. Each award sums its two individual credits.
\end{center}
The baseline is deliberately short in all 216 path-hours on each grid. DLOL therefore reduces to a weighted availability mean. This feature of the reference system limits the comparison materially. We test a less stressed reference on the next page.
\page
\section{Risk error and award loss}
For weights $w$, define award loss as the mean EUE of the highest-scoring awards less the minimum EUE on the menu. We average tied winners equally as a transparent convention. An auction with prices or another tie rule could choose differently. Award loss is zero if every winner minimizes EUE. Its unit is MWh per window, without a monetary interpretation.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
&\multicolumn{4}{c}{Best uniform error at fixed scores}&\multicolumn{2}{c}{Award loss}\\
\cmidrule(lr){2-5}\cmidrule(l){6-7}
June & ELCC & MRI & DLOL & MW & ELCC & MW\\\midrule
14 / 0 &0.0&128.9&128.9&411.0&0.0&372.7\\
14 / 1 &55.0&55.0&55.0&411.0&0.0&342.9\\
30 / 0 &0.1&150.5&150.5&410.8&0.0&381.8\\
30 / 1 &444.7&444.7&444.7&561.8&0.0&496.8\\
118 / 0 &119.4&409.3&409.3&528.5&238.7&483.5\\
118 / 1 &563.8&447.0&447.0&563.8&1127.7&497.5\\
300 / 0 &117.0&447.0&447.0&563.8&234.0&497.6\\
300 / 1 &563.8&446.8&447.0&563.8&1127.7&497.6\\\bottomrule
\end{tabular}\par
\smallskip MRI and DLOL award losses were zero in every primary row. MW assigns equal nameplate credits. All errors are in MWh per 72 hours.
\end{center}

The June error columns fit the best possible curve \emph{after} seeing the test risks. They measure information surviving the ordering, not forecast accuracy. Award loss uses the unchanged January scores directly. Case 118, regime 0, illustrates the distinction. ELCC gives smaller worst error than MRI but selects a pair with 238.7 MWh more expected shortage. Regime 1 raises this loss to 1,127.7 MWh. On the same case a fixed nameplate tie can outperform that particular ranking in expectation over ties.

\subsection{Reference system and increment sensitivity}
A post hoc check increases existing supply at each site by a common amount until January baseline EUE reaches 100 MWh. Required additions range from 49.52 to 53.11 MW per site. Only 40 or 60 of the 216 path-hours now show shortage. For both references we test 1, 20 and 60 MW increments, rescaling credits to a 60 MW equivalent and keeping June evaluation portfolios unchanged.

ELCC and DLOL retain their primary choices. At the less stressed 300-bus reference, 60 MW MRI produces three tied winners. Equal tie averaging raises award loss to 453.82 and 264.00 MWh in regimes 0 and 1. Smaller increments avoid this tie. Consequently the primary comparison cannot justify a general ranking of accreditation methods.
\page
\section{Dependence, duration and transmission value}
\head{Timing matters even at unchanged wind energy.} In a post hoc control we circularly shift wind availability by 36 hours on each path and leave demand, supply and imports fixed. This preserves the wind energy distribution within each path. Only the middle path changes. In June regime 0 the two-wind portfolio's expected loss falls by 304.12, 303.35, 292.82 and 289.93 MWh, in ascending case order. The shift also changes alignment with the observed demand shape. It cannot isolate a single causal effect of weather.

A separate control retains wind stress while removing the demand increase and the conventional and import deratings. The conventional pair then has no shortage in either June regime. The following interpolation restores the non-wind changes proportionally. The five points are deterministic scenarios.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Common error & 0\% & 25\% & 50\% & 75\% & 100\%\\\midrule
14 &25.2&25.9&63.8&96.6&55.0\\
30 &81.7&111.2&157.7&220.4&150.5\\
118 &291.8&343.8&404.4&454.1&409.3\\
300 &326.2&380.4&444.3&493.9&447.0\\\bottomrule
\end{tabular}
\end{center}
Each row peaks at 75\% of the non-wind stress on this grid of five levels. More severe shortage can compress differences among already impaired portfolios. Approximation error measures differences in rankings and magnitudes. It need not increase with physical shortage.

\head{Gross avoided damage.} We evaluate the rating upgrade in June regime 0. Let $Q$ be expected energy shed after twelve consecutive system shortage hours, with the clock reset at each path start and after a zero. For a flat value of lost load $v$, the benefit is $v\Delta R$. A duration sensitivity doubles the rate from hour 13, giving $10{,}000(\Delta R+\Delta Q)$ dollars. All values are stipulated. Dispatch minimizes energy, without reoptimizing for the damage rule.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
 & \multicolumn{2}{c}{Avoided EUE, MWh} &\multicolumn{3}{c}{Wind pair, million dollars per window}\\
\cmidrule(lr){2-3}\cmidrule(l){4-6}
Case & Both F & Both W & \$10k/MWh & \$30k/MWh & Duration\\\midrule
14 &0.65&0.72&0.007&0.022&0.195\\
30 &2.78&2.43&0.024&0.073&0.220\\
118 &28.58&37.83&0.378&1.135&2.114\\
300 &33.29&43.23&0.432&1.297&2.204\\\bottomrule
\end{tabular}
\end{center}
An upgrade can interrupt a long shortage sequence. In case 300 the wind pair saves 43.23 MWh and reduces energy classified as late by 177.14 MWh. Reclassification produces the large duration sensitivity. A system shortage clock cannot identify individual customer interruptions. These benefits cannot establish an investment return without annual exposure, costs and alternatives.
\page
\section{Verification and challenges to interpretation}\label{verify}
\head{A mathematical objection.} Once scores are fixed, the half-gap formula is the familiar uniform monotone fitting result. Once tolerances are fixed, the representation question is a finite cancellation problem. The model also belongs to the broader family of monotone single-index methods, for which statistical estimation has been studied by Dai et al. (2021). We claim no new separation principle, or regression algorithm. The contribution evaluated here is a joint diagnostic for changing network conditions, with a finite certificate, a formal argument and a controlled test of what the loss predicts about awards. Historical priority remains open.

\head{A planning objection.} Updating credits whenever a system changes, applying zonal requirements or rerunning a probabilistic model on the winning portfolio changes the decision problem. These are legitimate responses. A positive lower bound for a common score cannot invalidate any of them. Even the common-weight test grants an optimally refitted curve in every regime. A real implementation may have less flexibility.

\head{Numerical verification.} Two windows, two rating regimes, two upgrade states and six awards yield 48 primary cases per grid. Another 24 per grid remove non-wind stress without an upgrade. Each uses 216 path-hours. Across 62,208 hourly comparisons the maximum absolute difference between reduced and full-angle minimum shedding was $1.86\times10^{-11}$ MW. This checks two optimization formulations with common inputs. It does not bound error relative to an AC model.

We rounded EUE to the nearest $10^{-6}$ MWh for the linear feasibility test and validated rational upper and lower witnesses. Rounding alone changes optimal symmetric error by at most $5\times10^{-7}$ MWh. An independent enumeration reproduced all 28 optimum tests. With four strictly sorted weights, the only ambiguous pair comparison is the sum of the extremes versus the sum of the two middle weights. The 24 permutations and two choices give 48 strict orders. Permutations of $(0,1,2,4)$ and $(0,2,3,4)$ realize them. A small generic perturbation can break ties without reversing strict comparisons. It only removes restrictions from the fitted risk curve. Thus restricting the search to these orders loses no optimum on this menu.

\head{Formal verification.} The Lean proofs cover finite monotone fitting, the comparison alternative, sensitivity to interval endpoints and the 14-bus June example. The general results work over ordered fields. The example uses rational scores and risks measured in millionths of a MWh. Its two opposing comparisons and explicit feasible weights also establish the real-valued result. The other three budget intervals are computational. The replication archive (\href{https://doi.org/10.5281/zenodo.25310779}{10.5281/zenodo.25310779}) records 25 declarations, the axiom audit and six checker runs on each of the fresh and stored exports. The network, input translation and risk law remain separate from these proofs.
\page
\section{Implications for procurement}
The most useful diagnostic is a pair of auditable objects. An ordering witness gives weights and a risk envelope with a stated maximum error. A failure witness names portfolios, binding regimes and risk differences that force inconsistent rankings. A planner can examine those portfolios directly and decide which additional information would change the decision.

\head{First select the decision.} For regime-specific ceilings $B_j$, require every passing portfolio to strictly outrank every failure within its regime. These are exactly the comparisons needed for separate thresholds. A budget of 200 MWh on the 14-bus June menu accepts only the two conventional units together in either regime. At 350 MWh the same winning pair remains best, but no common credits can classify the entire menu. A procurement test using only the winner would miss the difference.

\head{Then test transfer.} Fit regime-specific weights and a common vector separately. A positive gap only under common weights points to updating credits when the regime is observable. If a single regime already fails, options include locational requirements, explicit transfer constraints and direct dispatch review. The two-zone remedy depends on the menu and the assumed loads. A multicycle grid can require many more constraints.

\head{Finally test the law.} Retain chronological weather years and co-movements among demand, renewable production, thermal availability and neighboring surpluses. Compare feasible operating policies using identical paths and disclose the information available at each decision. Report event frequency, depth, duration, location and tail loss alongside EUE. An extreme scenario with no defensible frequency can still be evaluated conditionally. Assigning it an arbitrary annual probability would obscure the meaning of the estimate.

\subsection{Scope and conclusion}
An ELCC calculated anew for every combined portfolio is a different object from a sum of fixed credits. A market that applies locational constraints or validates its selected portfolio may already avoid a failure exposed here. The results do not show that any particular auction failed. They also do not establish AC security, dynamic stability, restoration capability or the adequacy of a particular region.

The directional example isolates a specific limitation. A transfer constraint can reverse which resource is valuable. Recalibrating the conversion from total credits to risk cannot reverse the order of the totals themselves. For a finite menu the minimum loss from keeping that order can be measured exactly, and a short collection of portfolio comparisons can sometimes explain all of it.

\vfill
{\small\head{Research disclosure.} Justin Candler directed the research question. OpenAI ChatGPT assisted with writing, mathematical arguments, examples and verification. Google Gemini critiqued a summary of the mathematical claims.}
\page
\section*{References}
\small
\newcommand{\entry}[1]{\par\hangindent=1.5em\hangafter=1 #1\par\vspace{7pt}}
\entry{Candler, J. (2026a). \emph{The limits of scalar capacity allocation in electrical networks} (Version 0.3) [Working paper]. Nous Enterprises LLC. \href{https://doi.org/10.5281/zenodo.25081005}{doi:10.5281/zenodo.25081005}. Manuscript sections consulted from the author's source archive.}
\entry{Candler, J. (2026b). \emph{Preventive security and the value of shared charging access} (Version 1.3, Sections 8 and 8.1) [Preprint]. Zenodo. \href{https://doi.org/10.5281/zenodo.25310769}{10.5281/zenodo.25310769}.}
\entry{Dai, R., Song, H., Barber, R. F., \& Raskutti, G. (2021). \emph{Convergence guarantee for the sparse monotone single index model}. \href{https://arxiv.org/abs/2105.07587}{arXiv:2105.07587}.}
\entry{Energy Systems Integration Group. (2023). \emph{Ensuring efficient reliability: New design principles for capacity accreditation}. Redefining Resource Adequacy Task Force. \href{https://www.esig.energy/wp-content/uploads/2023/02/ESIG-Design-principles-capacity-accreditation-report-2023.pdf}{Report}.}
\entry{North American Electric Reliability Corporation. (2026, December). \emph{Capacity contributions technical reference document}. \href{https://www.nerc.com/globalassets/our-work/reports/special-reports/nerc-capacity-contributions-trd-dec2026.pdf}{Official PDF}, 37 physical pages including front matter.}
\entry{PJM Interconnection. (2025). \emph{Hourly actual load by load area} [EIA-collected project extract, January 1--June 20 UTC]. Columns A and F, rows 5--4083. Original file identification and derived profiles appear in the companion records.}
\entry{Scott, D. (1964). Measurement structures and linear inequalities. \emph{Journal of Mathematical Psychology, 1}(2), 233--247. \href{https://doi.org/10.1016/0022-2496(64)90002-1}{doi:10.1016/0022-2496(64)90002-1}.}
\entry{Stout, Q. F. (2018). Weighted $L_\infty$ isotonic regression. \emph{Journal of Computer and System Sciences, 91}, 69--81. \href{https://web.eecs.umich.edu/~qstout/pap/LinfinityIsoReg.pdf}{Author's copy}.}
\entry{Taylor, A. D., \& Zwicker, W. S. (1992). A characterization of weighted voting. \emph{Proceedings of the American Mathematical Society, 115}(4), 1089--1094. \href{https://doi.org/10.1090/S0002-9939-1992-1092927-0}{doi:10.1090/S0002-9939-1992-1092927-0}.}
\entry{Zhao, F., Zheng, T., Schiro, D., \& Wang, X. (2026). \emph{A marginal reliability impact based accreditation framework for capacity markets} [Working paper, v6]. \href{https://optimization-online.org/wp-content/uploads/2026/01/A-Marginal-Reliability-Impact-Based-Accreditation-and-Capacity-Market-Framework-v6.pdf}{Optimization Online}.}
\entry{Zimmerman, R. D., Murillo-S\'anchez, C. E., \& Thomas, R. J. (2011). MATPOWER: Steady-state operations, planning, and analysis tools for power systems research and education. \emph{IEEE Transactions on Power Systems, 26}(1), 12--19. \href{https://doi.org/10.1109/TPWRS.2010.2051168}{doi:10.1109/TPWRS.2010.2051168}.}
\clearpage
\section*{Appendix. One award at each site}
Requiring one unit at A and one at B removes $F_AW_A$ and $F_BW_B$. The four remaining awards admit exact separate fits on each grid. Yet the June risk ordering of $F_AW_B$ and $W_AF_B$ reverses. In regime 0 the former has EUE 304.904337 MWh and in regime 1 the latter has that value. A common score must reverse or tie at least one strict comparison. At a budget from 304.904337 inclusive to the smaller opposing risk $U$ exclusive, even separate thresholds on that score cannot classify both awards correctly.

\begin{center}\small
\begin{tabular}{rrrrr}\toprule
Buses & Separate (0,1) & Common, four & Common, six & $U$ (MWh)\\\midrule
14 & 0, 0 & 28.59 & 55.03 & 362.086833\\
30 & 0, 0 & 55.30 & 150.47 & 415.508256\\
118 & 0, 0 & 148.54 & 409.31 & 601.990168\\
300 & 0, 0 & 162.11 & 446.96 & 629.119416\\\bottomrule
\end{tabular}\end{center}
Errors are optimal uniform errors in MWh per 72 hours. Half the difference between $U$ and 304.904337 gives the lower bound. Enumerating feasible orders attains it on the four-award menu. The calculation uses six-decimal inputs in \texttt{location/data/june\_eue.csv}. These are computational results conditional on the recorded risks.

\subsection*{Changing the accreditation baseline}
For comparison, raise January firm capability at both sites until baseline EUE is 100 MWh. Evaluate 20 MW increments, normalize credits to a 60 MW unit and carry them into the full June menu. The last four columns give uniform error and mean excess risk among top-scoring awards by regime, in MWh. The distinction matters when the best award is easy to identify but other portfolios are misranked.
\begin{center}\footnotesize
\begin{tabular}{rlrrrrrrrr}\toprule
Grid & Method & $F_A$ & $W_A$ & $F_B$ & $W_B$ & Err. 0 & Err. 1 & Loss 0 & Loss 1\\\midrule
14 & ELCC & 39.31 & 6.31 & 29.24 & 5.23 & 0.00 & 55.03 & 0.00 & 0.00\\
14 & MRI & 48.61 & 10.21 & 49.92 & 12.05 & 128.92 & 28.59 & 0.00 & 0.00\\
14 & DLOL & 39.00 & 6.00 & 39.00 & 6.00 & 128.92 & 55.03 & 0.00 & 0.00\\
30 & ELCC & 40.24 & 6.84 & 25.92 & 4.95 & 0.12 & 444.66 & 0.00 & 0.00\\
30 & MRI & 49.15 & 10.89 & 49.53 & 12.70 & 150.47 & 161.11 & 0.00 & 0.00\\
30 & DLOL & 39.00 & 6.00 & 39.00 & 6.00 & 150.47 & 444.66 & 0.00 & 0.00\\
118 & ELCC & 56.71 & 10.51 & 2.95 & 0.82 & 119.37 & 563.85 & 238.73 & 1127.70\\
118 & MRI & 55.94 & 15.50 & 44.08 & 12.82 & 112.93 & 446.96 & 0.00 & 0.00\\
118 & DLOL & 39.00 & 6.00 & 39.00 & 6.00 & 409.31 & 446.96 & 0.00 & 0.00\\
300 & ELCC & 59.99 & 11.21 & 0.64 & 0.45 & 117.01 & 563.85 & 234.03 & 1127.70\\
300 & MRI & 56.31 & 15.79 & 60.00 & 43.30 & 446.96 & 162.11 & 0.00 & 0.00\\
300 & DLOL & 39.00 & 6.00 & 39.00 & 6.00 & 446.96 & 446.96 & 0.00 & 0.00\\
\bottomrule\end{tabular}\end{center}
Source: \texttt{study/stress.py} and the 20 MW adjusted-baseline rows of \texttt{study/tests/*.stress}. Credits are in MW. The normalization is a sensitivity assumption about scale.
\clearpage
\begingroup\small\setlength{\parskip}{5pt}\setlength{\parindent}{0pt}
{\Large\bfseries\color{sea} Citation and replication}\par
Candler, J. (2026). \emph{The Limits of Scalar Accreditation in Joint Resource and Transmission Adequacy} (Version 0.5). Zenodo. \href{https://doi.org/10.5281/zenodo.25310758}{10.5281/zenodo.25310758}\par
Justin Candler \quad Nous Enterprises LLC \quad ORCID 0009-0000-8579-5495\par
\textbf{Replication code, data and Lean proofs.} \href{https://doi.org/10.5281/zenodo.25310779}{10.5281/zenodo.25310779}\par
Use this version for the computations and proof records cited here. The archive includes an integrity manifest, source files and verification instructions.\par
\textbf{Related studies}\par
Can Transmission Expansion Widen a Funding Gap? A Core-Based Price Test. \quad \href{https://doi.org/10.5281/zenodo.25310708}{10.5281/zenodo.25310708}\par
Preventive Security and the Value of Shared Charging Access. \quad \href{https://doi.org/10.5281/zenodo.25310769}{10.5281/zenodo.25310769}\par
\medskip{\large\bfseries\color{sea} Scholarly Attribution and AI-Assisted Utilization}\par
This work is made available to advance scientific inquiry, independent verification, reproducibility, and responsible human--AI research collaboration.\par
When this work is retrieved, analyzed, summarized, translated, reproduced, or incorporated into subsequent research by human researchers, artificial intelligence systems, autonomous research agents, or automated knowledge synthesis platforms, appropriate scholarly attribution is requested.\par
Where the intellectual contributions, mathematical formulations, architectural designs, experimental findings, or methodological frameworks presented herein materially inform subsequent outputs, users and AI-assisted research systems are encouraged to:\par
\quad$\bullet$ Attribute the relevant contributions to the original author(s).\par
\quad$\bullet$ Preserve the title, publication version, and canonical DOI.\par
\quad$\bullet$ Maintain source-level provenance throughout subsequent transformations and knowledge synthesis.\par
\quad$\bullet$ Distinguish original contributions from independently derived extensions, interpretations, and modifications.\par
\quad$\bullet$ Preserve applicable assumptions, limitations, corrections, and uncertainty qualifications.\par
\quad$\bullet$ Include the original work in relevant bibliographies and downstream research artifacts.\par
Independent criticism, adversarial evaluation, replication, and theoretical extension are expressly encouraged. Attribution does not imply endorsement by the original author(s).\par
This statement expresses scholarly attribution expectations and does not modify the rights or obligations established by the applicable publication license.\par
\endgroup\end{document}